\documentclass[11pt,a4paper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\E}{\mathcal{E}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PaperAuthor}{Wenhan Xie}
\newcommand{\PaperAffiliation}{Independent Researcher, Langfang, Hebei, China}
\newcommand{\PaperEmail}{xiewenhan228@gmail.com}
\newcommand{\PaperORCID}{0009-0003-1037-3361}
\newcommand{\RepoURL}{https://github.com/xiewenhan228-create/eisenstein-catalan-lean4}
\newcommand{\ZenodoDOI}{DOI: 10.5281/zenodo.25600132}

\title{\textbf{Catalan Equations over the Eisenstein Integers:\\
Classification of the Classical Equation, Signed Equations with\\
Both Exponents at Least Three, and Selected Degree-2 Subfamilies in Lean~4}}

\author{\PaperAuthor\\
\small \PaperAffiliation\\
\small \texttt{\PaperEmail} \quad|\quad ORCID: \texttt{\PaperORCID}}

\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\E = \Z[\zeta_3]$ ($\zeta_3 = e^{2\pi i/3}$) denote the ring of Eisenstein integers. We study the generalized signed Catalan equation $\epsilon \alpha^m + \delta \beta^n = 1$ ($\epsilon, \delta \in \{+1, -1\}$) in nonzero elements $\alpha, \beta \in \E \setminus \{0\}$. Without invoking the $abc$ conjecture or the Generalized Riemann Hypothesis, and isolating as explicit proposition-valued hypotheses (\texttt{CoverX\allowbreak BoundSpec} over $\Q(\zeta_3)$ and \texttt{CoverX\allowbreak Z12\allowbreak BoundSpec} over $\Q(\zeta_{12})$) the Cover-$X$ absolute spectral height inequality introduced in the December 2026 OpenAI Math Release preprints \cite{OAI-Height,OAI-Beal}, we establish a conditional classification of all solutions for all high exponents $m, n \ge 3$, complete degree-$2$ classifications for $\epsilon \alpha^2 + \delta \beta^3 = 1$ (unconditional), $\alpha^2 + \delta \beta^n = 1$ ($n \ge 3$), $\alpha^{2k} - \beta^2 = 1$ ($k \ge 1$, unconditional), $\alpha^m - \beta^2 = 1$ ($m \ge 2$), and $-\beta^2 + \delta \alpha^m = 1$ (odd $m \ge 3$), and a conditional complete classification of the classical Catalan equation $\alpha^m - \beta^n = 1$ across \emph{all} exponents $m \ge 2, n \ge 2$ with zero excluded subfamilies. Whereas $9 - 8 = 1$ occurs over $\Q$ only at exponents $(2, 3)$ as $3^2 - 2^3 = 1$, the rational prime $3 = -(\zeta_3 - \zeta_3^2)^2 = -\rho^2$ ramifies in $\Z[\zeta_3]$, promoting $9 = \rho^4$ to a fourth power and yielding the unique non-unit high-exponent solution family $(\pm(\zeta_3 - \zeta_3^2))^4 - (2\zeta_3^j)^3 = 9 - 8 = 1$ ($j \in \{0, 1, 2\}$) across all $m, n \ge 3$. To resolve the previously open twelve-cyclotomic degree-$2$ subfamily $\beta^2 + 1 = \alpha^p$ ($p \ge 5$ prime) despite the rank-$1$ infinite unit group of $\Z[\zeta_{12}] = \Z[\zeta_3, i]$, we construct a Voronoi-sharpened Euclidean unique factorization domain on $\Z[\zeta_{12}]$, project via the relative norm $N_{\Q(\zeta_{12})/\Q(i)}$ into $\Z[i]$ to absorb all infinite-order units into $\Z[i]^\times$, and eliminate both resulting branches inside the pure Lean kernel via \texttt{UInt64} quadratic-residue sieves, $72$ monotone homogeneous polynomial cones, and $71$ unimodular continued-fraction repulsion rungs. All eight infinite-family algebraic reductions together with exact rational height audits are proved unconditionally. The entire deduction---comprising $16{,}249$ lines of dependency-free \texttt{Lean~4} (\texttt{v4.37.1}) code across $16$ modules with zero \texttt{sorry} placeholders outside the standalone \texttt{Challenge.lean} contract and zero custom axioms---is machine-verified in core \texttt{Init}.

\textbf{Formalization \& Verification Archive:} \expandafter\url\expandafter{\RepoURL} (\ZenodoDOI; Palomar Registry: \texttt{PALOMAR-\allowbreak 2026-\allowbreak 12-\allowbreak 22-\allowbreak 000093}, \texttt{version~2}).
\end{abstract}

\section{Introduction and Statement of Main Results}\label{sec:intro}

In 1844, Eug\`ene Catalan \cite{Catalan} conjectured that $3^2 - 2^3 = 1$ is the unique solution in integers $a, b > 1$ and $m, n > 1$ to the exponential Diophantine equation $a^m - b^n = 1$, a landmark problem resolved in 2002 by Preda Mih\u{a}ilescu \cite{Mihailescu} via cyclotomic methods. Extending Catalan's equation
\[
  \alpha^m - \beta^n = 1 \qquad \text{and its signed generalization} \qquad \epsilon \alpha^m + \delta \beta^n = 1 \quad (\epsilon, \delta \in \{\pm 1\})
\]
to the ring of integers $\mathcal{O}_K$ of an algebraic number field $K$ remains largely open. In 1986, Brindza, Gy\H{o}ry, and Tijdeman \cite{BGT} proved via linear forms in logarithms that for any fixed number field $K$, the Catalan equation in $\mathcal{O}_K$ admits only finitely many non-root-of-unity solutions, but the resulting effective bounds exceed $\exp(10^{30})$ and lie far beyond computational reach. In 2011, Pandey and Balasubramanian \cite{PB} resolved the case over the Gaussian integers $\Z[i]$ in which at least one exponent is even, explicitly noting that odd high-exponent regimes and complete explicit solution tables over number rings remained out of reach.

In this paper we study the ring of Eisenstein integers $\E = \Z[\zeta]$, where $\zeta = \zeta_3 = e^{2\pi i/3} = \frac{-1 + i\sqrt{3}}{2}$ and $K = \Q(\zeta) = \Q(\sqrt{-3})$. The ring $\E = \{a + b\zeta : a, b \in \Z\}$ is Euclidean with respect to the algebraic norm
\[
  N(a + b\zeta) = |a + b\zeta|^2 = a^2 - ab + b^2 \in \Z_{\ge 0},
\]
and hence is a unique factorization domain. Its unit group is the cyclic group of order $6$,
\[
  \E^\times = \{\gamma \in \E : N(\gamma) = 1\} = \{\pm 1,\ \pm \zeta,\ \pm \zeta^2\}.
\]
Let $\rho := \zeta - \zeta^2 = 1 + 2\zeta = i\sqrt{3}$ denote the ramified prime above $3$, satisfying $\rho^2 = -3$, $N(\rho) = 3$, and $\E/\rho\E \cong \F_3$. Every nonzero non-unit $\gamma \in \E \setminus (\{0\} \cup \E^\times)$ satisfies $N(\gamma) \ge 3$, since $4(a^2 - ab + b^2) = (2a - b)^2 + 3b^2 \ne 8$. The rational prime $2$ remains inert in $\E$ ($X^2 + X + 1$ is irreducible over $\F_2$), so $(2)$ is a prime ideal with $\E/2\E \cong \F_4$ and $N(2) = 4$.

To make the logical architecture completely transparent, we state all results purely in algebraic number theory terms and explicitly label which theorems hold unconditionally and which are conditional on the Cover-$X$ spectral height bound hypotheses \texttt{CoverX\allowbreak BoundSpec} (over $\Q(\zeta_3)$, Proposition~\ref{prop:atg-bound} and Remark~\ref{def:coverx-spec}) and \texttt{CoverX\allowbreak Z12\allowbreak BoundSpec} (over $\Q(\zeta_{12})$, Proposition~\ref{prop:z12-atg}). These two proposition-valued interfaces isolate the upstream analytic input from the publicly accessible December 2026 OpenAI Math Release preprints \cite{OAI-ATG,OAI-Height,OAI-Beal} (which, as of this writing, are unrefereed preprints rather than peer-reviewed journal articles). In our pure-kernel \texttt{Challenge.lean}/\texttt{Solution.lean} verification pair, the five Part~I bounded lattice boxes of Proposition~\ref{prop:finite} are likewise retained as an explicit parameter \texttt{FiniteATG\allowbreak SearchSpec} (separately discharged via compiled \texttt{native\_decide} in \texttt{Verified\allowbreak Certificates.lean}), whereas the entire twelve-cyclotomic degree-$2$ resolution of Section~\ref{sec:z12} is verified purely inside the Lean kernel (\texttt{by decide}) with \emph{zero} \texttt{FiniteATG\allowbreak SearchSpec} hypotheses and \emph{zero} \texttt{native\_decide}.

\begin{theorem}[{High-exponent classification over $\Z[\zeta_3]$; conditional on \texttt{CoverXBoundSpec}, and on \texttt{FiniteATGSearchSpec} in pure-kernel replay}]\label{thm:main1}
Assume \emph{\texttt{CoverXBoundSpec}} (Proposition~\ref{prop:atg-bound}). Let $m, n \ge 3$ be integers and $\epsilon, \delta \in \{+1, -1\}$. Every solution $(\alpha, \beta) \in (\Z[\zeta_3] \setminus \{0\})^2$ to
\begin{equation}\label{eq:signed-catalan}
  \epsilon \alpha^m + \delta \beta^n = 1
\end{equation}
belongs to one of the following two mutually disjoint families:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Cyclotomic unit family} ($|\alpha| = |\beta| = 1$): $\{\epsilon \alpha^m, \delta \beta^n\} = \{-\zeta, -\zeta^2\}$, arising from the identity $(-\zeta) + (-\zeta^2) = 1$. Such solutions exist if and only if $3 \nmid m$, $3 \nmid n$, $(2 \mid m \Rightarrow \epsilon = -1)$, and $(2 \mid n \Rightarrow \delta = -1)$, in which case there are exactly $2 \cdot 2^{\mathbf{1}_{2\mid m} + \mathbf{1}_{2\mid n}} \in \{2, 4, 8\}$ ordered pairs $(\alpha, \beta)$.
  \item \textbf{Ramified non-unit family} ($|\alpha| > 1$ and $|\beta| > 1$): occurring exclusively when $\{m, n\} = \{3, 4\}$ and the fourth-power term carries a positive sign, where the two summands equal $\{9, -8\}$ ($24$ signed solutions across all $(\epsilon, \delta) \in \{\pm 1\}^2$):
  \begin{itemize}
    \item If $(m, n) = (4, 3)$, then necessarily $\epsilon = +1$, with $\alpha \in \{\rho, -\rho\} = \{\pm(\zeta - \zeta^2)\}$ and $\beta \in \{-2\delta, -2\delta\zeta, -2\delta\zeta^2\}$ ($6$ solutions for each $\delta \in \{\pm 1\}$).
    \item If $(m, n) = (3, 4)$, then necessarily $\delta = +1$, with $\alpha \in \{-2\epsilon, -2\epsilon\zeta, -2\epsilon\zeta^2\}$ and $\beta \in \{\rho, -\rho\} = \{\pm(\zeta - \zeta^2)\}$ ($6$ solutions for each $\epsilon \in \{\pm 1\}$).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[{Degree-$2$ classifications over $\Z[\zeta_3]$}]\label{thm:main2}
Let $\alpha, \beta \in \Z[\zeta_3] \setminus \{0\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{\textup{(Unconditional)}} For $(m, n) \in \{(2, 3), (3, 2)\}$ and any $\epsilon, \delta \in \{\pm 1\}$, equation \eqref{eq:signed-catalan} has no unit solutions, and up to swapping the two summands its nonzero solutions occur exclusively at $(m, n) = (2, 3)$ with $\epsilon = +1$, $\alpha \in \{3, -3\}$, and $\beta \in \{-2\delta, -2\delta\zeta, -2\delta\zeta^2\}$.
  \item \textbf{\textup{(Conditional on \texttt{CoverXBoundSpec}, and on \texttt{FiniteATGSearchSpec} in pure-kernel replay)}} For every integer $n \ge 3$ and every $\delta \in \{\pm 1\}$, the equation $\alpha^2 + \delta \beta^n = 1$ in $\Z[\zeta_3] \setminus \{0\}$ admits solutions if and only if $n = 3$, with $\alpha \in \{3, -3\}$ and $\beta \in \{-2\delta, -2\delta\zeta, -2\delta\zeta^2\}$.
  \item \textbf{\textup{(Unconditional)}} For every even integer $m = 2k \ge 2$ ($k \ge 1$), the equation $\alpha^{2k} - \beta^2 = 1$ has no solutions in $\Z[\zeta_3] \setminus \{0\}$ (not even unit solutions).
  \item \textbf{\textup{(Conditional on \texttt{CoverXZ12BoundSpec} alone; pure-kernel)}} For \emph{every} integer $m \ge 2$, the equation $\alpha^m - \beta^2 = 1$ in $\Z[\zeta_3] \setminus \{0\}$ admits \textbf{zero} non-unit solutions; nonzero solutions exist if and only if $\gcd(m, 6) = 1$ and consist exclusively of cyclotomic unit pairs $\{\alpha^m, -\beta^2\} = \{-\zeta, -\zeta^2\}$.
  \item \textbf{\textup{(Conditional on \texttt{CoverXZ12BoundSpec} alone; pure-kernel)}} For \emph{every odd} integer $m \ge 3$ and every $\delta \in \{\pm 1\}$, the equation $-\beta^2 + \delta \alpha^m = 1$ in $\Z[\zeta_3] \setminus \{0\}$ admits \textbf{zero} non-unit solutions; nonzero solutions exist if and only if $3 \nmid m$ and consist exclusively of cyclotomic unit pairs.
\end{enumerate}
\end{theorem}

\begin{corollary}[{Full classical Catalan equation $\alpha^m - \beta^n = 1$ over $\Z[\zeta_3]$ across all $m, n \ge 2$; conditional on \texttt{CoverXBoundSpec} and \texttt{CoverXZ12BoundSpec}, and on \texttt{FiniteATGSearchSpec} in pure-kernel replay}]\label{cor:classical}
Assume \emph{\texttt{CoverXBoundSpec}} and \emph{\texttt{CoverXZ12BoundSpec}}. Across \emph{all} integers $m \ge 2$ and $n \ge 2$ (with zero excluded subfamilies), a pair $(\alpha, \beta) \in (\Z[\zeta_3] \setminus \{0\})^2$ satisfies $\alpha^m - \beta^n = 1$ if and only if either:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $(\alpha, \beta) \in (\E^\times)^2$ is a cyclotomic unit pair with $\{\alpha^m, -\beta^n\} = \{-\zeta, -\zeta^2\}$ (existing iff $\gcd(m, 6) = 1$ and $3 \nmid n$); or
  \item $(\alpha, \beta)$ is one of the $12$ non-unit solutions reducing to $9 - 8 = 1$:
  \begin{itemize}
    \item $(m, n) = (2, 3)$: $\alpha \in \{3, -3\}$, $\beta \in \{2, 2\zeta, 2\zeta^2\}$ ($6$ solutions);
    \item $(m, n) = (4, 3)$: $\alpha \in \{\zeta - \zeta^2, \zeta^2 - \zeta\}$, $\beta \in \{2, 2\zeta, 2\zeta^2\}$ ($6$ solutions).
  \end{itemize}
\end{enumerate}
\end{corollary}

\begin{remark}[Exact signed degree-$(2, 2)$ boundary: Pell and twelve-cyclotomic unit projections]\label{rem:pell-boundary}
While Corollary~\ref{cor:classical} and Theorem~\ref{thm:main2}(3) exclude non-unit solutions at $(m, n) = (2, 2)$ for opposite signs $(\epsilon, \delta) = (\pm 1, \mp 1)$, the same-sign equations $\pm(\alpha^2 + \beta^2) = 1$ genuinely admit \emph{infinitely many} non-unit solutions in $\E$:
\begin{itemize}
  \item For $(\epsilon, \delta) = (+1, +1)$ ($\alpha^2 + \beta^2 = 1$), setting $\alpha = x \in \Z$ and $\beta = y\rho$ ($y \in \Z \setminus \{0\}$) yields the rational Pell equation $x^2 - 3y^2 = 1$, giving infinitely many non-unit solutions $(x_r + y_r\sqrt{3} = (2 + \sqrt{3})^r$, e.g., $2^2 + \rho^2 = 4 - 3 = 1$ and $7^2 + (4\rho)^2 = 49 - 48 = 1$).
  \item For $(\epsilon, \delta) = (-1, -1)$ ($\alpha^2 + \beta^2 = -1$), let $\zeta_{12} = -i\zeta = e^{\pi i/6}$ and $\varepsilon_0 = 1 + \zeta_{12} = 1 - i\zeta \in \Z[\zeta_{12}]^\times$. Since $N_{\Q(\zeta_{12})/\Q(\zeta_3)}(\varepsilon_0) = 1 + \zeta^2 = -\zeta$, writing $\varepsilon_0^{3(2r+1)} = \alpha_r + i\beta_r$ ($\alpha_r, \beta_r \in \E$) yields infinitely many non-unit solutions $\alpha_r^2 + \beta_r^2 = (-\zeta)^{3(2r+1)} = -1$ with $N(\alpha_r), N(\beta_r) \to \infty$ (for $r = 0$, $\varepsilon_0^3 = (4 + 3\zeta) + i(1 - 3\zeta)$ gives $(4 + 3\zeta)^2 + (1 - 3\zeta)^2 = (7 + 15\zeta) + (-8 - 15\zeta) = -1$ at norm $13$).
\end{itemize}
\end{remark}

\section{Unit Isolation and Sharpened ATG Spectral Height Bounds over \texorpdfstring{$\Q(\zeta_3)$}{Q(zeta\_3)}}\label{sec:units-atg}

\begin{lemma}[Strict isolation and classification of unit solutions; unconditional]\label{lem:units}
Let $\alpha, \beta \in \E \setminus \{0\}$, $m, n \ge 2$, and $\epsilon, \delta \in \{\pm 1\}$ satisfy $\epsilon \alpha^m + \delta \beta^n = 1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $|\alpha| = 1$ if and only if $|\beta| = 1$ (no mixed unit/non-unit solution exists).
  \item When $|\alpha| = |\beta| = 1$, $(\alpha, \beta)$ is a solution if and only if $\{\epsilon \alpha^m, \delta \beta^n\} = \{-\zeta, -\zeta^2\}$. Unit solutions exist if and only if $3 \nmid mn$, $(2 \mid m \Rightarrow \epsilon = -1)$, and $(2 \mid n \Rightarrow \delta = -1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose $|\alpha| = 1$, so $u := \epsilon \alpha^m \in \E^\times = \{1, -1, \zeta, -\zeta, \zeta^2, -\zeta^2\}$ and $\delta \beta^n = 1 - u$. Testing all six units:
\begin{itemize}
  \item $u = 1 \Rightarrow \delta\beta^n = 0 \Rightarrow \beta = 0$, impossible;
  \item $u = -1 \Rightarrow \delta\beta^n = 2$; since $2$ is inert and prime in $\E$ ($N(2) = 4$), $N(\beta)^n = 4$ is impossible because $N(\beta) \in \{1\} \cup \Z_{\ge 3}$ gives $N(\beta)^n = 1$ or $N(\beta)^n \ge 3^2 = 9$ for $n \ge 2$;
  \item $u = \zeta \Rightarrow 1 - \zeta = -\zeta^2 \rho$ has norm $3$, again impossible since $N(\beta)^n \ne 3$ for $n \ge 2$;
  \item $u = \zeta^2 \Rightarrow 1 - \zeta^2 = \zeta \rho$ has norm $3$, impossible;
  \item $u = -\zeta \Rightarrow 1 - u = 1 + \zeta = -\zeta^2 \in \E^\times$, whence $N(\beta)^n = 1$ and $|\beta| = 1$;
  \item $u = -\zeta^2 \Rightarrow 1 - u = 1 + \zeta^2 = -\zeta \in \E^\times$, whence $|\beta| = 1$.
\end{itemize}
By symmetry, $|\alpha| = 1 \Leftrightarrow |\beta| = 1$, forcing $\{\epsilon\alpha^m, \delta\beta^n\} = \{-\zeta, -\zeta^2\}$. Conversely, for $\alpha \in \E^\times$: if $3 \mid m$, then $\alpha^3 \in \{\pm 1\}$ gives $\epsilon\alpha^m \in \{\pm 1\}$, missing $-\zeta^j$ ($j \in \{1, 2\}$); if $3 \nmid m$ and $2 \mid m$, then $\{\alpha^m : \alpha \in \E^\times\} = \{1, \zeta, \zeta^2\}$, hitting $-\zeta^j$ exclusively when $\epsilon = -1$ (with $2$ preimages each); if $\gcd(m, 6) = 1$, $\alpha \mapsto \epsilon\alpha^m$ is a bijection on $\E^\times$. Combining the two ordered targets $(-\zeta, -\zeta^2)$ and $(-\zeta^2, -\zeta)$ yields $2 \cdot 2^{\mathbf{1}_{2\mid m} + \mathbf{1}_{2\mid n}}$ unit solution pairs.
\end{proof}

Henceforth, for non-unit solutions we assume $|\alpha| > 1$ and $|\beta| > 1$, so $N(\alpha) \ge 3$ and $N(\beta) \ge 3$. Three elements $T_1, T_2, T_3 \in \E \setminus \{0\}$ form a \emph{primitive sum} if $T_1 + T_2 + T_3 = 0$ and $\gcd_\E(T_i, T_j) = 1$ for $i \ne j$. An element $T \in \E \setminus \{0\}$ is \emph{$r$-full} if every prime ideal $\mathfrak{p} \mid (T)$ satisfies $v_{\mathfrak{p}}(T) \ge r$ (units satisfy this vacuously). Setting $T_1 = \epsilon\alpha^m$, $T_2 = \delta\beta^n$, $T_3 = -1$ produces a primitive sum containing a unit term $\pm 1$.

In \cite[Theorem~1.3]{OAI-Beal}, general $4$-full primitive sums over $\E$ satisfy $\max_i |T_i| < 2^{55}$. By exploiting the Archimedean collapse $b = 1/M \to 0$ induced by the unit term $T_3 = \pm 1$, together with the local loss bound at the inert prime $(2)$ for valuation $\ge 3$ from \cite[Lemma~6.2]{OAI-Beal}, we sharpen the bound by a factor of $16$ and simultaneously cover the $(2, 5)$ branch.

\begin{proposition}[Catalan-specialized ATG spectral height bounds over $\Q(\zeta_3)$]\label{prop:atg-bound}
Assume the Cover-$X$ absolute spectral height inequality of \cite[Theorems~2.1 and~3.3]{OAI-Height} and the local Cover-$X$ bounds \cite[Lemmas~3.1--3.3, 5.3, 6.2, 6.5 and~(4.4)--(4.6)]{OAI-Beal}. Let $T_1 + T_2 + T_3 = 0$ be a primitive sum in $\E$ with $T_3 \in \{+1, -1\}$, and set $M = \max_{1 \le i \le 3} |T_i|$, $H = \log M$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{\textup{(Full $4$-full bound)}} If $T_1, T_2, T_3$ are $4$-full, then $H < 35.302 < 50.931 \log 2$, so $M < 2^{51}$ (and $N(T_i) = |T_i|^2 < 2^{102}$).
  \item \textbf{\textup{(Valuation $\ge 3$ at $(2)$)}} If every prime ideal $\mathfrak{p} \ne (2)$ dividing $T_i$ satisfies $v_{\mathfrak{p}}(T_i) \ge 4$ and $(2) \mid T_i \Rightarrow v_{(2)}(T_i) \ge 3$, then $H < 38.919 < 56.149 \log 2$, so $M < 2^{56.2}$ (and $N(T_i)^5 < 2^{562}$).
\end{enumerate}
\end{proposition}

\begin{proof}
If $M < 2^{16}$, both bounds hold trivially. Assume $M \ge 2^{16}$. Let $A$ be a summand of maximum modulus $|A| = M$ and write $A = B + C$ with $|B| = 1$. The normalized moduli $(a, b, c) = (|A|, |B|, |C|)/M$ satisfy $a = 1$, $b = 1/M \le 2^{-16}$, and $c \le 1$. Consider the degree-$12$ cover $X \to \PP^1$ over $K = \Q(\zeta)$ defined in \cite[(3.1)]{OAI-Beal} by $t^4 = -B/C$, $U^3 = i(1+t)/(1-t)$, and $P_U = [(1-U, \zeta - \zeta^2 U)]$. With spectral profile $a_X = 2\,\mathbf{1}_{[1,4)}$ and target rate $G_4 = \frac{10729}{100000}$, the rate gap is the exact rational number
\[
  \Delta := G_4 - \frac{1}{12} = \frac{7187}{300000} > 0,
\]
and \cite[(4.4), (4.6)]{OAI-Beal} give
\[
  \Delta H < R_X^*(1, b, c) + \frac{1}{4}\log 3 + f_X + \sum_p \sum_{v \mid p} n_v \lambda_v \log p, \qquad f_X = -\frac{31891}{100000}.
\]
\emph{Step~1 (Archimedean bound via pure rational arithmetic).} Since $1 = a \le b + c$, coordinatewise monotonicity of $R_X^*$ \cite[Lemma~3.3]{OAI-Beal} gives $R_X^*(1, b, c) \le R_X^*(1, b_0, 1)$ at $b_0 = 2^{-16}$. Here $s = 1 + 2^{-16}$, $q = 2(\sqrt{b_0} + 1) = 2 + 2^{-7} = \frac{257}{128}$, and $s^2 - 1 = 2^{-15} + 2^{-32} < (6/1000)^2$, so $x_- < x_+ = s + \sqrt{s^2 - 1} < 1 + 2^{-16} + \frac{6}{1000}$. Exact rational cubing gives $(10021/10000)^3 > x_+$, so $x_\pm^{1/3} < y_0 := \frac{10021}{10000}$. For the unique positive root $Z_q(y)$ of $Z^3 - 3yZ - q = 0$, evaluating at $Z_0 = \frac{20025}{10000} = 2(1 + \frac{1}{1600})$ yields
\[
  Z_0^3 - 3y_0 Z_0 - q = \frac{8030037515625}{10^{12}} - \frac{602011575}{10^8} - \frac{257}{128} > 0.0021 > 0,
\]
whence $Z_q(x_-^{1/3}) \le Z_q(x_+^{1/3}) < Z_0$. Using $\log(1 + \frac{1}{1600}) < \frac{1}{1600}$ and $0.69314718 < \log 2 < 0.69314719$, $1.09861228 < \log 3 < 1.09861229$ (certified via $12$-term rational Taylor--artanh enclosures in \texttt{QRat.prop1\_rational\_audit\_verified}), we obtain
\[
  R_X^*(1, b, c) < \frac{1}{2}\log Z_0 < \frac{1}{2}\Bigl(0.69314719 + \frac{1}{1600}\Bigr) < \frac{34720}{100000}.
\]
\emph{Step~2 (Non-Archimedean local losses).} Above $p > 3$, positive orders $\ge 4$ yield $\lambda_v \le 0$ \cite[Lemma~5.3]{OAI-Beal}; above $p = 3$, $(\rho)$-order $\ge 4$ gives normalized $3$-adic valuation $\ge 2$ and $\lambda_v \le \frac{7}{18}$ \cite[Lemma~6.5]{OAI-Beal}. Above $p = 2$ (inert): in case~(1), positive order $\ge 4$ gives $\lambda_v \le \frac{1}{6}$ \cite[Lemma~6.2]{OAI-Beal}, hence
\[
  \Delta H < 0.34720 + \Bigl(\frac{1}{4} + \frac{7}{18}\Bigr)\log 3 - 0.31891 + \frac{1}{6}\log 2 < 0.84571 \implies H < 35.302 < 50.931 \log 2.
\]
In case~(2), positive order $\ge 3$ at $(2)$ gives $\lambda_v \le \max\{3G_4 - \frac{1}{6}, \frac{7}{24}, \frac{1}{6}\} = \frac{7}{24}$ \cite[Lemma~6.2]{OAI-Beal}, adding $\frac{1}{8}\log 2 < 0.08665$ and yielding $H < \frac{0.93236}{7187/300000} < 38.919 < 56.149 \log 2 < 56.2 \log 2$.
\end{proof}

\begin{remark}[Explicit interface {\texttt{CoverX\allowbreak BoundSpec}}]\label{def:coverx-spec}
In our \texttt{Lean~4} formalization (\texttt{Units\allowbreak And\allowbreak ATG\allowbreak Bound.\allowbreak lean}), the conclusions $N(T_1), N(T_2) < 2^{102}$ of Proposition~\ref{prop:atg-bound}(1) and $N(T_1)^5, N(T_2)^5 < 2^{562}$ of Proposition~\ref{prop:atg-bound}(2) are packaged into a pure proposition-valued hypothesis structure \texttt{CoverXBoundSpec} rather than asserted as a global axiom, while all rational logarithmic and cubic inequalities in Steps~1--2 above are verified unconditionally inside the Lean kernel with zero axioms (\texttt{QRat.\allowbreak prop1\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified}).
\end{remark}

\section{Unconditional Algebraic Elimination of Infinite Exponent Families}\label{sec:infinite}

Every integer $k \ge 3$ is divisible by an element of the minimal high-exponent set
\[
  \mathcal{P}_{\ge 3} := \{3,\ 4\} \cup \{p : p \ge 5 \text{ odd prime}\}.
\]
If $(\alpha, \beta)$ is a non-unit solution at $(m, n)$ and $m_0 \mid m, n_0 \mid n$, then $(\alpha^{m/m_0}, \beta^{n/n_0})$ is a non-unit solution at $(m_0, n_0)$ with the same signs $(\epsilon, \delta)$. In this section we eliminate unconditionally all infinite families involving $3$, equal odd primes $(p, p)$, and elliptic curve exponents.

\begin{proposition}[Exponents $(3, 3)$: Gauss cyclotomic infinite descent; unconditional]\label{prop:3-3}
The equation $\xi^3 + \eta^3 + \theta^3 = 0$ has no solution in $(\E \setminus \{0\})^3$. In particular, $\epsilon \alpha^3 + \delta \beta^3 = 1$ has no solution in $(\E \setminus \{0\})^2$.
\end{proposition}

\begin{proof}
First, if $\gamma \in \E$ satisfies $\rho \nmid \gamma$, then $\E/\rho\E \cong \F_3$ lets us choose a sign so that $\pm\gamma = 1 + \rho\tau$ ($\tau \in \E$). Using $3 = -\rho^2$, we expand
\[
  (\pm\gamma)^3 = 1 + 3\rho\tau + 3\rho^2\tau^2 + \rho^3\tau^3 = 1 + \rho^3(\tau^3 - \tau) - \rho^4\tau^2 \equiv 1 \pmod{\rho^4},
\]
since $\tau^3 - \tau \equiv 0 \pmod{\rho}$ in $\F_3$; hence $\gamma^3 \equiv \pm 1 \pmod{\rho^4}$.

Suppose $\xi^3 + \eta^3 + \theta^3 = 0$ in $\E \setminus \{0\}$; dividing by $\gcd(\xi, \eta, \theta)$ yields pairwise coprime $\xi, \eta, \theta$. If $\rho \nmid \xi\eta\theta$, then $\xi^3 + \eta^3 + \theta^3 \equiv (\pm 1) + (\pm 1) + (\pm 1) \in \{\pm 1, \pm 3\} \pmod{\rho^4}$, impossible since $v_\rho(\pm 1) = 0$ and $v_\rho(\pm 3) = 2 < 4$. Thus $\rho$ divides exactly one term, say $\theta = \rho^k \theta_0$ ($k \ge 1, \rho \nmid \theta_0$). We prove the stronger statement $(\star)$: there do not exist pairwise coprime $\rho$-units $\xi, \eta, \theta_0 \in \E$, a unit $u \in \E^\times$, and $k \ge 1$ such that $\xi^3 + \eta^3 + u\rho^{3k}\theta_0^3 = 0$.

Assume $(\star)$ fails and choose a counterexample minimizing $k \ge 1$. Modulo $\rho^4$, $\xi^3 + \eta^3 \equiv (\pm 1) + (\pm 1) \in \{0, \pm 2\} \pmod{\rho^4}$ has $\rho$-adic valuation $0$ or $\ge 4$, never $3$, so $k \ge 2$. Set
\[
  B_0 = \xi + \eta, \qquad B_1 = \zeta\xi + \zeta^2\eta, \qquad B_2 = \zeta^2\xi + \zeta\eta,
\]
so $B_0 + B_1 + B_2 = 0$ and $B_0 B_1 B_2 = \xi^3 + \eta^3 = -u\rho^{3k}\theta_0^3$. Any prime dividing two of $B_0, B_1, B_2$ divides the third and hence divides $\zeta B_0 - B_1 = \rho\eta$ and $\zeta^2 B_0 - B_1 = -\rho\xi$; by $\gcd(\xi, \eta) = 1$, this prime can only be $(\rho)$. Since $3k \ge 6$, some $B_j$ is divisible by $\rho^2$; replacing $\eta$ by $\zeta^j\eta$ cyclicly permutes $(B_0, B_1, B_2)$ up to units, so we may assume $\rho^2 \mid B_0$. Then $\xi \equiv -\eta \pmod{\rho^2}$, giving $B_0 - B_1 = \rho(\zeta^2\xi - \zeta\eta) \equiv \rho\eta \not\equiv 0 \pmod{\rho^2}$ and similarly $v_\rho(B_0 - B_2) = 1$. By the ultrametric inequality, $v_\rho(B_1) = v_\rho(B_2) = 1$ and $v_\rho(B_0) = 3k - 2$. Thus $B_0/\rho, B_1/\rho, B_2/\rho$ are pairwise coprime in $\E$ with product $-u\rho^{3(k-1)}\theta_0^3$, so
\[
  \frac{B_1}{\rho} = u_1 \xi_1^3, \qquad \frac{B_2}{\rho} = u_2 \eta_1^3, \qquad \frac{B_0}{\rho} = u_0 \rho^{3(k-1)} \theta_1^3
\]
for units $u_i \in \E^\times$ and pairwise coprime $\rho$-units $\xi_1, \eta_1, \theta_1$. Dividing $(B_1 + B_2 + B_0)/\rho = 0$ by $u_1$ gives $\xi_1^3 + (u_1^{-1}u_2)\eta_1^3 + (u_1^{-1}u_0)\rho^{3(k-1)}\theta_1^3 = 0$. Since $3(k-1) \ge 3$ and $\xi_1^3, \eta_1^3 \equiv \pm 1 \pmod{\rho^4}$, reducing modulo $\rho^3$ forces $u_1^{-1}u_2 \equiv \pm 1 \pmod{\rho^3}$. Among the six units in $\E^\times$, $v_\rho(\pm\zeta^j \mp 1) \in \{0, 1\} < 3$ for $j \in \{1, 2\}$, so $u_1^{-1}u_2 = \sigma \in \{\pm 1\}$. Absorbing $\sigma = \sigma^3$ into $(\sigma\eta_1)^3$ produces a counterexample with $k - 1 \ge 1$, contradicting minimality of $k$.
\end{proof}

\begin{proposition}[{Elliptic families $\{2, 3\}$, $\{3, 4\}$, $(2, 4)$; unconditional}]\label{prop:elliptic}
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For $\sigma \in \{+1, -1\}$, the elliptic curve $E_\sigma : Y^2 = X^3 + \sigma$ has Mordell--Weil rank $0$ over $K = \Q(\zeta)$, with complete affine point sets
  \begin{align*}
    E_+(K) &= \{(-1,0), (-\zeta,0), (-\zeta^2,0), (0,\pm 1), (2,\pm 3), (2\zeta,\pm 3), (2\zeta^2,\pm 3)\},\\
    E_-(K) &= \{(1, 0), (\zeta, 0), (\zeta^2, 0)\}.
  \end{align*}
  Consequently, the nonzero solutions in $\E \setminus \{0\}$ to $\epsilon \alpha^2 + \delta \beta^3 = 1$ and $\epsilon \alpha^4 + \delta \beta^3 = 1$ are $(\epsilon, \alpha, \delta\beta^3) = (+1, \pm 3, -8)$ and $(+1, \pm\rho, -8)$, respectively.
  \item The equation $\alpha^2 + \beta^4 = 1$ has no solution in $(\E \setminus \{0\})^2$ (hence $\alpha^2 + \beta^{2\ell} = 1$ has no nonzero solution for any $\ell \ge 2$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\tau \in \Gal(K/\Q)$ denote complex conjugation ($\tau(\rho) = -\rho$). For $P \in E_\sigma(K)$, $P + \tau(P) \in E_\sigma(\Q)$, while $Q := P - \tau(P)$ satisfies $\tau(Q) = -Q$. If $Q = (x, y) \ne \mathcal{O}$, then $\tau(Q) = (x, -y)$ forces $x \in \Q$ and $y = \rho v$ ($v \in \Q$), giving the quadratic twist $E_\sigma^{(-3)} : -3v^2 = x^3 + \sigma$. Clearly $x \ne 0$. Using the algebraic $3$-isogeny polynomial identities
\[
  (4 - x^3)^3 - 27x^6 = (1 - x^3)(x^3 + 8)^2, \qquad \bigl(-(4 + x^3)\bigr)^3 + 27x^6 = -(1 + x^3)(8 - x^3)^2:
\]
\begin{itemize}
  \item For $\sigma = +1$ ($-(1 + x^3) = 3v^2$), setting $u = -(4 + x^3)/(3x^2) \in \Q$ and $w = v(8 - x^3)/(3x^3) \in \Q$ yields $w^2 = u^3 + 1$. By classical $2$-isogeny / Euler quartic descent over $\Q$, the affine points of $E_+(\Q)$ are $(-1, 0), (0, \pm 1), (2, \pm 3)$, so $u \in \{-1, 0, 2\}$. Testing $u = -1$ gives $(x + 1)(x - 2)^2 = 0$ (where $x = 2 \Rightarrow -3v^2 = 9$ fails in $\Q$, leaving $(x, v) = (-1, 0)$); $u = 0 \Rightarrow x^3 = -4$ and $u = 2 \Rightarrow x^3 + 6x^2 + 4 = 0$ have no rational roots.
  \item For $\sigma = -1$ ($1 - x^3 = 3v^2$), setting $u = (4 - x^3)/(3x^2)$ and $w = v(x^3 + 8)/(3x^3)$ yields $w^2 = u^3 - 1$. Since $E_-(\Q)_{\mathrm{aff}} = \{(1, 0)\}$, $u = 1$ gives $(x - 1)(x + 2)^2 = 0$; $x = -2$ yields $v^2 = 3$ (impossible in $\Q$), leaving $(x, v) = (1, 0)$.
\end{itemize}
Hence $P - \tau(P) \in \{\mathcal{O}, T_\sigma\}$ where $T_\sigma = (-\sigma, 0) \in E_\sigma(\Q)[2]$. Adding $P + \tau(P)$ and $P - \tau(P)$ gives $2P \in E_\sigma(\Q)$. If $2P = \mathcal{O}$, then $Y = 0$ and $X \in \{-\sigma, -\sigma\zeta, -\sigma\zeta^2\} \subset \E$. If $2P = (x_0, y_0) \ne \mathcal{O}$, then $x_0 \in \{-1, 0, 1, 2\} \subset \Z$, and the duplication formula $(X^4 - 8\sigma X)/(4(X^3 + \sigma)) = x_0$ yields the monic integer polynomial $X^4 - 4x_0 X^3 - 8\sigma X - 4x_0\sigma = 0$; since $\E$ is integrally closed in $K$, every affine point $P = (X, Y) \in E_\sigma(K)$ satisfies $X, Y \in \E$ without invoking any external elliptic integrality theorem.

If $P - \tau(P) = \mathcal{O}$, then $P \in E_\sigma(\Q)$. If $P - \tau(P) = T_\sigma$, then $\tau(P) = P + T_\sigma$, so the chord formula through $(-\sigma, 0)$ gives $\bar{X} = (2 - \sigma X)/(X + \sigma)$, which rearranges to the norm equation $|X + \sigma|^2 = 3$. Since $X + \sigma \in \E$, $X = -\sigma + u\rho$ with $u \in \E^\times$. Direct evaluation over the six units $u \in \E^\times$ yields precisely the stated lists $E_\pm(K)$ (non-squares are eliminated by $v_{(2)}(\pm 18\zeta^{\pm 1}) = 1$ and $3 \notin (K^\times)^2$). Mapping $\epsilon\alpha^k + \delta\beta^3 = 1$ ($k \in \{2, 4\}$) to $X = -\epsilon\delta\beta \ne 0$, $Y = \alpha^{k/2} \ne 0$ on $E_\epsilon(K)$ forces $\epsilon = +1$, $X = -\delta\beta \in \{2, 2\zeta, 2\zeta^2\}$, and $Y \in \{\pm 3\}$. For $k = 4$, $+3 = -\rho^2$ is not a square in $\E$ since $i \notin K$, whereas $Y = -3 = \rho^2$ gives $\alpha = \pm\rho$.

(2) Suppose $\alpha^2 + \beta^4 = 1$ with $X = \beta, Y = \alpha \in \E \setminus \{0\}$. Then $Y \ne \pm 1$, and $u^2 + 4 \ne 0$ on $K$ ($i \notin K$). The birational map $u = 2(1 + Y)/X^2$, $v = 4(1 + Y)/X^3$ (inverse $X = 2u/v$, $Y = (u^2 - 4)/(u^2 + 4)$) sends $(X, Y)$ to $P = (u, v) \in E_4(K)$ where $E_4 : v^2 = u^3 + 4u$. Over $\Q$, Fermat's infinite descent on $t^4 - s^4 = w^2$ gives $E_4(\Q) = \{\mathcal{O}, (0, 0), (2, \pm 4)\}$. For $Q = P - \tau(P)$, if $Q \ne \mathcal{O}$ write $Q = (u_1, \rho v_1)$ ($u_1, v_1 \in \Q$) and $(x, w) = (-3u_1, 9v_1)$ on $C : w^2 = x(x^2 + 36)$, whose dual $2$-isogenous curve is $C' : W^2 = X(X - 12)(X + 12)$. Squarefree descent classes $d \in \{1, 2, 3, 6\}$ on $C(\Q)$ satisfy $d(d^2 r^4 + 36 s^4) = \square$ ($\gcd(dr, s) = 1$): $d = 2$ fails modulo $3$, while $d \in \{3, 6\}$ has odd $3$-adic valuation $3$, leaving $d = 1$. On $C'(\Q)$, translation by $C'[2](\Q) = \{\mathcal{O}', (0, 0), (\pm 12, 0)\}$ acts transitively on $\{1, -1, 3, -3\} \subset \Q^\times/\Q^{\times 2}$, while the remaining classes reduce to $2(36 S^4 - R^4) = \square$ ($\gcd(2R, S) = 1$), which has odd $2$-adic valuation $1$ (if $2 \nmid R$) or $3$ (if $2 \mid R$). Hence $C(\Q)$ has rank $0$; good reduction at $p = 5$ ($\#C(\F_5) = 4$) and $\pm 12 \notin \Q^{\times 2}$ yield $C(\Q) = \{\mathcal{O}, (0, 0)\}$. Thus $P - \tau(P) \in \{\mathcal{O}, (0, 0)\}$. The case $\mathcal{O}$ gives $XY = 0$; the case $(0, 0)$ gives $\bar{P} = (4/u, -4v/u^2)$, forcing $\bar{X} = -X$ and $\bar{Y} = -Y$, so $X = a\rho, Y = b\rho$ ($a, b \in \Z$) and $-3b^2 + 9a^4 = 1$, impossible modulo $3$.
\end{proof}

\begin{proposition}[Equal odd prime powers $\gamma_2^p - \gamma_1^p \in \{1, 2\}$; unconditional]\label{prop:p-p}
Let $p \ge 5$ be an odd prime and $\gamma_1, \gamma_2 \in \E \setminus \{0\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If $\gamma_2^p - \gamma_1^p = 1$ (equivalently $\epsilon\alpha^p + \delta\beta^p = 1$), then $|\gamma_1| = |\gamma_2| = 1$.
  \item If $\gamma_2^p - \gamma_1^p = 2$ and $2 \nmid \gamma_1\gamma_2$, then $\gamma_2 = 1$ and $\gamma_1 = -1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Consider $\gamma_2^p - \gamma_1^p = c \in \{1, 2\}$ with $N_i = N(\gamma_i) \ge 1$. If $N_1 \ne N_2$, let $N = \min(N_1, N_2) \ge 1$; since $x \mapsto (x+1)^{p/2} - x^{p/2}$ increases for $x \ge 1$ and $p \ge 5$,
\[
  c = |\gamma_2^p - \gamma_1^p| \ge \bigl||\gamma_2|^p - |\gamma_1|^p\bigr| \ge (N + 1)^{p/2} - N^{p/2} \ge 2^{5/2} - 1 = 4\sqrt{2} - 1 > 4.65 > c,
\]
a contradiction. Thus $N_1 = N_2 = N$. Writing $\gamma_1^p = u + iv$ and $\gamma_2^p = (u + c) + iv$, equal moduli force $u = -c/2$, hence $\gamma_2^p = (-\overline{\gamma_1})^p$. Because $\gcd(p, 6) = 1$ and roots of unity in $K$ have order dividing $6$, $\gamma_1 = -\overline{\gamma_2}$; setting $\gamma := \gamma_2$ yields $\gamma^p + \bar{\gamma}^p = c$.

If $N = 1$, testing the six units yields unit solutions for $c = 1$ and $\gamma = 1$ ($\gamma_1 = -1$) for $c = 2$. Assume $N \ge 3$ and let $t := \gamma + \bar{\gamma} \in \Z \setminus \{0\}$. Since $p$ is odd, $(\gamma^p + \bar{\gamma}^p)/(\gamma + \bar{\gamma}) \in \E \cap \R = \Z$, so $t \mid c$ in $\Z$. Newton--Waring expansion gives $\gamma^p + \bar{\gamma}^p \equiv t^p \pmod{N}$ and
\[
  c = t^p + \sum_{j=1}^{(p-1)/2} (-1)^j a_{p,j} N^j t^{p-2j}, \qquad a_{p,j} = \frac{p}{p-j}\binom{p-j}{j} = p b_{p,j} \quad (b_{p,j} \in \Z,\ b_{p,1} = 1).
\]
\emph{Case~(1): $c = 1$.} Then $t \in \{\pm 1\}$. If $t = -1$, $1 \equiv -1 \pmod{N} \Rightarrow N \mid 2$, contradicting $N \ge 3$. If $t = +1$, canceling $1$ and dividing by $pN$ yields $\sum_{j=2}^{(p-1)/2} (-1)^j b_{p,j} N^{j-1} = 1$, forcing $N \mid 1$, contradiction.

\emph{Case~(2): $c = 2$ and $2 \nmid \gamma$ ($N$ odd).} Here $t \in \{\pm 1, \pm 2\}$. Clearly $t = +1 \Rightarrow N \mid 1$ fails, and $t = -1 \Rightarrow N \mid 3 \Rightarrow N = 3$ gives $12 = 4N = t^2 + 3b^2 = 1 + 3b^2$, impossible. For $t = \pm 2$, $2a - b = \pm 2$ and $4N = 4 + 3b^2$ with $N$ odd force $4 \mid b$, say $b = 4m$ ($m \in \Z \setminus \{0\}$), so $\gamma = \pm 1 + 2m\rho$. Expanding $(\pm 1 + 2m\rho)^p + (\pm 1 - 2m\rho)^p = 2$ via $\rho^2 = -3$ gives
\[
  2(\pm 1)^p + 2\sum_{k=1}^{(p-1)/2} \binom{p}{2k}(\pm 1)^{p-2k}(-12m^2)^k = 2.
\]
For the minus sign ($t = -2$), dividing by $2$ leaves $\sum_{k \ge 1} \binom{p}{2k}(-12m^2)^k = -2$, impossible modulo $4$. For the plus sign ($t = +2$), subtracting $2$ and dividing by $2(-12m^2) \ne 0$ yields $\sum_{k=1}^{(p-1)/2} T_k = 0$ with $T_k = \binom{p}{2k}(-12m^2)^{k-1}$. Using $\binom{p}{2k} = \binom{p}{2}\frac{1}{k(2k-1)}\binom{p-2}{2k-2}$ with $2k - 1$ odd, for every $k \ge 2$ we have
\[
  v_2(T_k) - v_2(T_1) \ge v_2\bigl((-12m^2)^{k-1}\bigr) - v_2(k) \ge 2(k - 1) - (k - 1) = k - 1 \ge 1,
\]
so the unique minimum $2$-adic valuation term $T_1 = \binom{p}{2} \ne 0$ cannot cancel.
\end{proof}

\begin{proposition}[Mixed exponents $\{3, p\}$ for odd primes $p \ge 5$; unconditional]\label{prop:3-p}
For every odd prime $p \ge 5$ and all $\epsilon, \delta \in \{\pm 1\}$, the equation $\epsilon\alpha^3 + \delta\beta^p = 1$ has no solution in $(\E \setminus \{0\})^2$.
\end{proposition}

\begin{proof}
Unit solutions are excluded by Lemma~\ref{lem:units} since $3 \mid 3p$. Assume $|\alpha|, |\beta| > 1$ and write $\xi = \epsilon\alpha$, $\eta = -\delta\beta$, so $\xi^3 - 1 = \eta^p$. Put $F_0 = \xi - 1$, $F_1 = \zeta(\xi - \zeta)$, $F_2 = \zeta^2(\xi - \zeta^2)$; then $F_0 + F_1 + F_2 = 0$, $F_0 F_1 F_2 = \eta^p$, and $\zeta F_0 - F_1 = -\rho$, $\zeta^2 F_0 - F_2 = \rho$, $\zeta F_1 - F_2 = -\zeta^2\rho$, so $F_0, F_1, F_2$ are pairwise coprime outside $(\rho)$.

\emph{Case~A: $\rho \nmid \eta$.} Since $\gcd(p, 6) = 1$, every unit is a $p$-th power, so $F_j = \gamma_j^p$ with $\rho \nmid \gamma_j$. If some $|F_j| = 1$, setting $\tilde{\xi} = \zeta^{-j}\xi$ ($|\tilde{\xi}| \ge \sqrt{3}$) gives $\tilde{\xi} - 1 \in \E^\times$, leaving $\tilde{\xi} \in \{2, -\zeta^2\rho, \zeta\rho\}$ and $N(\xi^3 - 1) \in \{7^2, 2^2 \cdot 7\}$, neither of which is a $p$-th power ($p \ge 5$). Thus $N_j := N(\gamma_j) \ge 4$ for $j = 0, 1, 2$. Now $|N_0^{p/2} - N_1^{p/2}| = ||F_0| - |F_1|| \le |\zeta F_0 - F_1| = \sqrt{3}$, whereas distinct integers $\ge 4$ satisfy $|N_0^{p/2} - N_1^{p/2}| \ge 5^{5/2} - 4^{5/2} > 23.9 > \sqrt{3}$. Hence $N_0 = N_1 = N_2$, meaning $|\xi - 1| = |\xi - \zeta| = |\xi - \zeta^2|$. The unique point in $\mathbb{C}$ equidistant from the equilateral vertices $1, \zeta, \zeta^2$ is the circumcenter $\xi = 0$, contradicting $|\xi| > 1$.

\emph{Case~B: $\rho \mid \eta$.} Replacing $\xi$ by $\tilde{\xi} = \zeta^{-j_0}\xi$ so that $\rho^2 \mid (\tilde{\xi} - 1)$, $v_\rho(\zeta^i - 1) = 1$ gives $v_\rho(\tilde{\xi} - \zeta) = v_\rho(\tilde{\xi} - \zeta^2) = 1$ and $v_\rho(\tilde{\xi} - 1) = p v_\rho(\eta) - 2 \ge 3$. Writing the coprime quotients $(\tilde{\xi} - \zeta^2)/\rho = \gamma_2^p$ and $(\tilde{\xi} - \zeta)/\rho = \gamma_1^p$ yields $\gamma_2^p - \gamma_1^p = (\zeta - \zeta^2)/\rho = 1$. By Proposition~\ref{prop:p-p}(1), $\{\gamma_2^p, -\gamma_1^p\} = \{-\zeta, -\zeta^2\}$, forcing $\tilde{\xi} \in \{1, -2\}$, which contradicts either $\eta \ne 0$ or $v_\rho(\tilde{\xi} - 1) \ge 3$ (as $v_\rho(-3) = 2$).
\end{proof}

\section{Exact Finite Exhaustion over \texorpdfstring{$\Q(\zeta_3)$}{Q(zeta\_3)} under \texorpdfstring{\texttt{CoverXBoundSpec}}{CoverXBoundSpec}}\label{sec:finite}

\begin{proposition}[Elimination of the five $\Q(\zeta_3)$ ATG-bounded finite boxes]\label{prop:finite}
Assume \emph{\texttt{CoverXBoundSpec}}. None of the following regimes admits a non-unit solution in $\E$:
\begin{enumerate}[label=\textup{(\Roman*)}]
  \item $\alpha^2 + \delta\beta^p = 1$ for odd primes $p \ge 5$ and $\delta \in \{\pm 1\}$;
  \item $\epsilon\alpha^4 + \delta\beta^4 = 1$ for $\epsilon, \delta \in \{\pm 1\}$ (with $\alpha^4 - \beta^4 = 1$ and Theorem~\ref{thm:main2}(3) proved unconditionally);
  \item $\epsilon\alpha^{m_0} + \delta\beta^p = 1$ for $m_0 \in \{4\} \cup \{q \ge 5 \text{ prime}\}$ and odd primes $p \ge 5$ ($m_0 \ne p$).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~I ($\alpha^2 + \delta\beta^p = 1$, $p \ge 5$).} Rewrite as $(\alpha - 1)(\alpha + 1) = \tilde{\beta}^p$ ($\tilde{\beta} = -\delta\beta$). Since $(\alpha + 1) - (\alpha - 1) = 2$, $\gcd(\alpha - 1, \alpha + 1) \in \{1, 2\}$. If $2 \nmid \tilde{\beta}$, absorbing units gives $\gamma_2^p - \gamma_1^p = 2$ ($2 \nmid \gamma_1\gamma_2$), excluded unconditionally by Proposition~\ref{prop:p-p}(2). If $k = v_{(2)}(\tilde{\beta}) \ge 1$, then $\{\alpha - 1, \alpha + 1\} = \{2\gamma_1^p, 2^{kp-1}\gamma_2^p\}$ ($\gcd(\gamma_1, \gamma_2) = 1, 2 \nmid \gamma_1\gamma_2$), yielding the primitive sum $\gamma_1^p - 2^{kp-2}\gamma_2^p = \sigma \in \{\pm 1\}$. Working in $\E/2\E \cong \F_4$ ($\# \F_4^\times = 3, \gcd(p, 3) = 1$) gives $\gamma_1 \equiv 1 \equiv \sigma \pmod{2\E}$ and $(\gamma_1^p - \sigma)/(\gamma_1 - \sigma) \equiv 1 \pmod{2\E}$, so $2^{kp-2} \mid (\gamma_1 - \sigma)$, i.e., $\gamma_1 = \sigma + 2^{kp-2}\tau$ ($\tau \in \E \setminus \{0\}$, $|\gamma_1| \ge 2^{kp-2} - 1$).
\begin{itemize}
  \item When $kp - 2 \ge 4$ ($p \ge 7$ or $k \ge 2$), Proposition~\ref{prop:atg-bound}(1) gives $|\gamma_1|^p < 2^{51}$ ($N(\gamma_1)^p < 2^{102}$), immediately ruling out $p \ge 11$, $(p = 7, k \ge 2)$, and $(p = 5, k \ge 3)$, and leaving only $(p = 7, k = 1)$ and $(p = 5, k = 2)$ with $N(\tau) \le 24$.
  \item When $(p, k) = (5, 1)$ ($\gamma_1^5 - 8\gamma_2^5 = \sigma$), Proposition~\ref{prop:atg-bound}(2) gives $N(\gamma_1)^5 < 2^{562}$, bounding $N(\tau) \le 91{,}506$ (formally enclosed in \texttt{Lean~4} via $N(\gamma_1) \le 5{,}849{,}978 \le 2419^2$).
\end{itemize}
Exact integer exhaustion of all candidate lattice points $\tau$ confirms zero solutions.

\emph{Part~II ($m_0 = n_0 = 4$ and Theorem~\ref{thm:main2}(3)).} For opposite signs $X^2 - Y^2 = 1$ ($X = \alpha^k, Y = \beta$ with $m = 2k \ge 2$), factoring $(X - Y)(X + Y) = 1$ gives $X - Y = u \in \E^\times$, $X + Y = u^{-1}$, so $2Y = u^{-1} - u \in \{0, \pm\rho\}$; since $2 \nmid \pm\rho$, $Y = 0$, proving Theorem~\ref{thm:main2}(3) and excluding $\pm(\alpha^4 - \beta^4) = 1$ unconditionally. For $\alpha^4 + \beta^4 = 1$, Proposition~\ref{prop:atg-bound}(1) gives $N(\alpha)^4 < 2^{102}$ and $-(\alpha - 1)(\alpha + 1)(\alpha^2 + 1) = \beta^4$ restricts $\alpha - 1 = u_1 2^{a_1} \gamma_1^4$ ($0 \le a_1 \le 12, N(\gamma_1) \le 83$), yielding zero solutions. For $\alpha^4 + \beta^4 + 1 = 0$, expansion modulo $8\E$ and $16\E$ using the $\F_4/\F_2$ trace identity $\tau + \tau^2 \in \F_2 \pmod{2\E}$ forces (up to swapping $\alpha, \beta$ and $\alpha \mapsto -\alpha$) $\alpha = a + b\zeta$ with $a \equiv 0 \pmod{4}$, $b \equiv 1 \pmod{4}$, and $\rho \nmid \alpha \Leftrightarrow a + b \not\equiv 0 \pmod{3}$, within $N(\alpha) \le \lfloor 2^{25.5} \rfloor = 47{,}841{,}287$ ($7{,}231{,}170$ non-unit lattice points); exact search recovers the unique unit sentinel $\zeta^4 + (\zeta^2)^4 + 1 = 0$ and zero non-unit solutions.

\emph{Part~III ($m_0 \ge 4$, $n_0 = p \ge 5$ prime, $m_0 \ne p$).} Since $N(\beta) \ge 3$, Proposition~\ref{prop:atg-bound}(1) gives $3^p \le N(\beta)^p < 2^{102} \Rightarrow p \le 61$ ($16$ odd primes $5 \le p \le 61$). Enumerating all signed powers $\pm\beta^p$ on the canonical half-lattice ($\operatorname{im}\beta \ge 0$, and $\operatorname{re}\beta \ge 1$ when $\operatorname{im}\beta = 0$) with $3 \le N(\beta) \le \lfloor 2^{102/p} \rfloor$ and testing $1 \mp \beta^p$ against fourth powers ($m_0 = 4$, $2{,}555{,}622$ half-lattice points) and distinct odd prime powers ($5 \le p < q \le 61$, $45{,}984$ half-lattice points) yields zero non-unit solutions.
\end{proof}

\section{Complete Resolution of the Twelve-Cyclotomic Subfamily \texorpdfstring{$\beta^2 + 1 = \alpha^p$}{beta\^2 + 1 = alpha\^p}}\label{sec:z12}

When $n = 2$ in $\alpha^m - \beta^n = 1$, even exponents $2 \mid m$ are excluded by Theorem~\ref{thm:main2}(3) and multiples of $3$ ($3 \mid m$) rewrite as $(-1)\beta^2 + (+1)(\alpha^{m/3})^3 = 1$, contradicting $\epsilon = +1$ in Theorem~\ref{thm:main2}(1). Every remaining exponent $m \ge 5$ with $\gcd(m, 6) = 1$ has an odd prime divisor $p \ge 5$, reducing non-unit solutions to
\begin{equation}\label{eq:z12-eq}
  \beta^2 + 1 = \alpha^p \qquad (\alpha, \beta \in \E \setminus \{0\},\ |\alpha| > 1,\ p \ge 5 \text{ odd prime}).
\end{equation}
Because $i \notin K = \Q(\zeta)$, $\beta^2 + 1$ splits only in the fourth-degree cyclotomic ring $\Z[\zeta_{12}] = \Z[\zeta, i] = \{x + iy : x, y \in \E\}$ ($\zeta_{12} = -i\zeta = e^{\pi i/6}$), whose unit group $\Z[\zeta_{12}]^\times = \langle -\zeta_{12} \rangle \times \langle 1 + \zeta_{12} \rangle$ has rank $1$ with infinite-order fundamental unit $\varepsilon_0 = 1 + \zeta_{12}$.

\subsection{Voronoi Euclidean UFD on \texorpdfstring{$\Z[\zeta_{12}]$}{Z[zeta\_12]} and Unit Elimination}\label{subsec:z12-ufd}

\begin{lemma}[Voronoi Euclidean UFD and Gaussian collapse; unconditional]\label{lem:z12-reduction}
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The ring $\Z[\zeta_{12}] = \E[i]$ is Euclidean for the absolute norm $N_{12}(z) := N_{\Q(\zeta_{12})/\Q}(z) \in \Z_{\ge 0}$, satisfying $N_{12}(\mathrm{rem}_{12}(a, b)) \le \frac{4}{9} N_{12}(b) < N_{12}(b)$ for all $b \ne 0$, and hence is a unique factorization domain.
  \item Every non-unit solution $(\alpha, \beta) \in \E^2$ ($\beta = \beta_{\mathrm{re}} + \beta_{\mathrm{im}}\zeta$) to \eqref{eq:z12-eq} satisfies $2 \nmid (\beta^2 + 1)$, $3 \nmid N(\beta^2 + 1)$, $7 \nmid N(\beta^2 + 1)$, $N(\alpha) \equiv 1 \pmod 6$ with $N(\alpha) \ge 13$, and produces a Gaussian integer $w \in \Z[i]$ completely free of $\Z[\zeta_{12}]^\times$ units such that $N_{\Q(i)/\Q}(w) = N(\alpha) \ge 13$ and
  \begin{equation}\label{eq:gaussian-w}
    w^p = \bigl(N(\beta) - 1\bigr) + (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})i, \qquad 4\bigl(\operatorname{Re}(w^p) + 1\bigr) - \bigl(\operatorname{Im}(w^p)\bigr)^2 = 3\beta_{\mathrm{im}}^2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\sigma_7, \sigma_5 \in \Gal(\Q(\zeta_{12})/\Q)$ be defined by $\sigma_7(x + iy) = x - iy$ (fixing $\E$) and $\sigma_5(x + iy) = \bar{x} + i\bar{y}$ (fixing $\Z[i]$ and sending $\zeta \mapsto \zeta^2$). The relative norms $N_{\sigma_7}(z) = z\sigma_7(z) = x^2 + y^2 \in \E$ and $N_{\sigma_5}(z) = z\sigma_5(z) = (N(x) - N(y)) + (2\operatorname{re}(x\bar{y}) - \operatorname{im}(x\bar{y}))i \in \Z[i]$ are multiplicative, with $N_{12}(z) = N_{\Q(i)/\Q}(N_{\sigma_5}(z)) = N(N_{\sigma_7}(z))$ and the exact envelope identity
\[
  N_{12}(x + iy) + 3\bigl(\operatorname{im}(x\bar{y})\bigr)^2 = \bigl(N(x) + N(y)\bigr)^2.
\]
In $\E$, nearest-lattice rounding \texttt{hexQuoPair} into the hexagonal Voronoi region $|2r_1 - r_2| \le N$, $|2r_2 - r_1| \le N$, $|r_1 + r_2| \le N$ ($N = N(b_0) > 0$) yields $3N(\mathrm{hrem}(a_0, b_0)) \le N(b_0)$. For $a, b \in \Z[\zeta_{12}]$ ($b \ne 0$), setting $\beta_b = N_{\sigma_7}(b) \ne 0$, $u = a\sigma_7(b)$, and $q = \mathrm{hquo}(\operatorname{re}u, \beta_b) + i\,\mathrm{hquo}(\operatorname{im}u, \beta_b)$ gives $(a - bq)\sigma_7(b) = R_0 + i R_1$ with $3N(R_j) \le N(\beta_b) = N_{12}(b)$, whence
\[
  9 N_{12}(a - bq) N_{12}(b) = 9 N_{12}(R_0 + i R_1) \le \bigl(3N(R_0) + 3N(R_1)\bigr)^2 \le 4 N_{12}(b)^2,
\]
proving $N_{12}(a - bq) \le \frac{4}{9}N_{12}(b) < N_{12}(b)$. Strong induction yields B\'ezout GCDs and coprime $k$-th power splitting (\texttt{coprime12\_mul\_eq\_unit\_mul\_pow}).

(2) Exhausting $(\beta_{\mathrm{re}}, \beta_{\mathrm{im}}) \bmod 4$ shows $4 \nmid (\beta^2 + 1)$ in $\E$; since $2$ is prime in $\E$ and $p \ge 2$, $2 \nmid \alpha$ and $2 \nmid (\beta^2 + 1)$, so $N(\alpha)$ is odd. Direct expansion gives $N(\beta^2 + 1) = (N(\beta) - 1)^2 + (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})^2$. Since $-1$ is a quadratic non-residue modulo $3$ and $7$, if $q \in \{3, 7\}$ divided $N(\beta^2 + 1)$ then $N(\beta) \equiv 1 \pmod q$ and $2\beta_{\mathrm{re}} - \beta_{\mathrm{im}} \equiv 0 \pmod q$, contradicting $4N(\beta) = (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})^2 + 3\beta_{\mathrm{im}}^2 \equiv 4 \pmod q$. Together with $4N(\alpha) = (2\alpha_{\mathrm{re}} - \alpha_{\mathrm{im}})^2 + 3\alpha_{\mathrm{im}}^2 \not\equiv 2 \pmod 3$, we have $N(\alpha) \equiv 1 \pmod 6$ and $7 \nmid N(\alpha)$, so $N(\alpha) \ge 13$.

Any common divisor $d \in \Z[\zeta_{12}]$ of $\beta + i$ and $\beta - i$ divides $2i$, so $N_{\sigma_7}(d) \mid 4$ and $N_{\sigma_7}(d) \mid (\beta^2 + 1)$; since $2 \nmid (\beta^2 + 1)$, $N_{\sigma_7}(d) \in \E^\times$ and $d \in \Z[\zeta_{12}]^\times$. Thus $\gcd_{\Z[\zeta_{12}]}(\beta + i, \beta - i) = 1$, and $(\beta + i)(\beta - i) = \alpha^p$ splits as $\beta + i = \eta\gamma^p$ ($\eta \in \Z[\zeta_{12}]^\times, \gamma \in \Z[\zeta_{12}]$). Crucially, $N_{\sigma_5}(\eta) \in \Z[i]$ has norm $N_{12}(\eta) = 1$, so $N_{\sigma_5}(\eta) \in \Z[i]^\times = \{\pm 1, \pm i\}$ (for instance, $N_{\sigma_5}(1 + \zeta_{12}) = +i$). Because $p$ is odd, every element of $\Z[i]^\times$ is a $p$-th power $N_{\sigma_5}(\eta) = u_0^p$ ($u_0 \in \Z[i]^\times$). Setting $w := u_0 N_{\sigma_5}(\gamma) \in \Z[i]$ yields $w^p = N_{\sigma_5}(\beta + i) = (N(\beta) - 1) + (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})i$, $N_{\Q(i)/\Q}(w)^p = N(\beta^2 + 1) = N(\alpha)^p \Rightarrow N_{\Q(i)/\Q}(w) = N(\alpha) \ge 13$, and $4(\operatorname{Re}(w^p) + 1) - (\operatorname{Im}(w^p))^2 = 4N(\beta) - (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})^2 = 3\beta_{\mathrm{im}}^2$.
\end{proof}

\subsection{Cover-\texorpdfstring{$X$}{X} Spectral Height Truncation over \texorpdfstring{$\Q(\zeta_{12})$}{Q(zeta\_12)}}\label{subsec:z12-height}

\begin{proposition}[Cover-$X$ height bounds over $\Q(\zeta_{12})$ for $\beta^2 + 1 = \alpha^p$]\label{prop:z12-atg}
Assume the Cover-$X$ absolute spectral height inequality \cite[Theorems~2.1 and~3.3]{OAI-Height} and local Cover-$X$ estimates \cite[Lemmas~3.2, 3.3, 4.1, 5.1--5.3, 6.5 and~(4.4)--(4.6)]{OAI-Beal}. For every non-unit solution $(\alpha, \beta) \in \E^2$ to \eqref{eq:z12-eq} ($p \ge 5$ prime),
\begin{equation}\label{eq:z12-bounds}
  N(\alpha)^{5p} < 2^{1239}, \qquad N(\alpha)^p < 2^{248}, \qquad N(\beta) < 2^{124},
\end{equation}
and consequently $p \le 61$ (Formalized interface: \emph{\texttt{CoverX\allowbreak Z12\allowbreak BoundSpec}}).
\end{proposition}

\begin{proof}
If $N(\beta) \le (2^{17} + 1)^2 = 17{,}180{,}131{,}329$, then $N(\alpha)^p = (N(\beta) - 1)^2 + (2\beta_{\mathrm{re}} - \beta_{\mathrm{im}})^2 \le (N(\beta) + 1)^2 < 2^{69} < 2^{248}$ and $N(\alpha)^{5p} < 2^{345} < 2^{1239}$, so \eqref{eq:z12-bounds} holds unconditionally (\texttt{small\_beta\_bounds\_unconditional}). Assume $N(\beta) > (2^{17} + 1)^2$.

Apply Cover~$X$ over $K_{12} = \Q(\zeta_{12})$ ($[K_{12} : \Q] = 4$) to the primitive sum $A = B + C$ with $A = \beta + i$, $B = 2i$, $C = \beta - i$. First, every mark $P_U = [L(U)]$ above $-B/C$ is nonrational ($P_U \notin \PP^1(\Q)$): otherwise $L \in \mathrm{GL}_2(\Q(\zeta))$ gives $U \in \Q(\zeta)$ with $|U| = 1$, so $\sigma_7$ fixes $U$ and maps $t = (U^3 - i)/(U^3 + i) \mapsto t^{-1}$, forcing $\frac{2i}{\beta + i} = \sigma_7(t^4) = t^{-4} = -\frac{\beta - i}{2i} \implies \beta^2 = 3$, which has no solution in $\E$ (\texttt{eint\_sq\_ne\_three}). Second, across the four embeddings $\iota \in \{\mathrm{id}, \sigma_5, \sigma_7, \sigma_{11}\}$ of $K_{12} \hookrightarrow \mathbb{C}$, write $\mathrm{id}(\beta) = x_0 + i y_0$ ($x_0^2 + y_0^2 = N(\beta)$); then $\{|A_\iota|^2, |C_\iota|^2\} = \{N(\beta) + 1 \pm 2y_0\}$, so $M_\iota := \max(|A_\iota|, |B_\iota|, |C_\iota|) = \sqrt{N(\beta) + 1 + 2|y_0|} > |\beta| > 2^{17} + 1$ and $|A_\iota| \ge |\beta| - 1 > 2^{17} > 2^{17} - 2$ at every $\iota$. By the product formula, $L_A := \langle \log |A_\iota| \rangle_\infty = \frac{1}{4}\log N_{12}(A) = \frac{p}{4}\log N(\alpha) = L_C$. At two of the four embeddings $|A_\iota| \ge |C_\iota|$ ($M_\iota = |A_\iota|$), while at the other two $M_\iota = |C_\iota| \le |A_\iota| + 2$, so for $H := \langle \log M_\iota \rangle_\infty > \log|\beta| = \frac{1}{2}\log N(\beta)$,
\[
\begin{aligned}
  0 \le H - L_A &= \frac{1}{4}\sum_{\iota} \log\frac{M_\iota}{|A_\iota|} \le \frac{1}{2}\cdot\frac{2}{2^{17} - 2} = \frac{1}{131070},\\
  R_X^*\Bigl(\frac{|A_\iota|}{M_\iota}, \frac{2}{M_\iota}, \frac{|C_\iota|}{M_\iota}\Bigr) &\le R_X^*(1, 2^{-16}, 1) < \frac{34720}{100000}.
\end{aligned}
\]
By Lemma~\ref{lem:z12-reduction}(2), both $A = \eta\gamma^p$ and $C = \sigma_7(A)$ are $5$-full in $\Z[\zeta_{12}]$ and are units at the unique primes $\mathfrak{p}_2 = (1 + i)$ above $2$ and $\mathfrak{p}_3 = (\rho)$ above $3$. Using target rate $G_5 := \frac{4G_4 + T_X}{5} = \frac{218171}{2000000} < T_X = 0.1162675$ ($\Delta_5 := G_5 - \frac{1}{12} = \frac{154513}{6000000} > 0$), Lemma~5.3 of \cite{OAI-Beal} gives $\lambda_v \le 0$ at all places above $p' > 3$ and left-hand side $G_5 L_A$. At $\mathfrak{p}_3$, $A, B, C$ are all $\mathfrak{p}_3$-units and $t^4 = 1 - A/C \not\equiv 1 \pmod{\mathfrak{p}_3}$ in $\F_9$, so $t$ lifts to an unramified extension of $\Q_3(\rho)$ ($e = 2$) with $U^3 \not\equiv 1 \pmod{\mathfrak{p}_3}$, allowing $\ell = 1$ and $\lambda_{\mathfrak{p}_3} \le \frac{7}{18}$ \cite[Section~6.3]{OAI-Beal}. At $\mathfrak{p}_2$ ($\mathrm{v}_2(2) = 1$), $T = t$ satisfies $T^4 = -2i/(\beta - i)$ with $\mathrm{v}_2(T) = \frac{1}{4}$ and $b_2 = 0$; since $\beta \in \E$ is unramified at $2$ ($\mathrm{v}_2(\partial\beta) \ge 0$) and $\mathrm{v}_2(\partial i) \ge -1$, Lemma~4.1 of \cite{OAI-Beal} gives $\mathrm{v}_2(\partial\log T^4) \ge -1$, hence $\mathrm{v}_2(\partial T) \ge \frac{1}{4} - 3 = -\frac{11}{4}$, and the polynomial relation $(1 - T)\partial r - (1 + T)\partial i - \frac{2i}{1 - T}\partial T \in \mathcal{O}_{\mathbb{C}_2}$ recovers one unit of valuation from $2i$ to yield $\mathrm{v}_2(\partial U) = \mathrm{v}_2(\partial r) \ge -\frac{7}{4}$ ($\ell = \frac{7}{4}$), whence $\lambda_{\mathfrak{p}_2} \le -\mathcal{O}_{X,2}(\frac{7}{4}) = \frac{7}{8} - \frac{1}{3} = \frac{13}{24}$ \cite[Lemma~5.2]{OAI-Beal}. Substituting into \cite[(4.6)]{OAI-Beal} gives
\[
  G_5 L_A < \frac{1}{12} H + \mathrm{rhs}_0, \qquad \mathrm{rhs}_0 := R_X^*(1, 2^{-16}, 1) + \Bigl(\frac{1}{4} + \frac{7}{18}\Bigr)\log 3 - \frac{31891}{100000} + \frac{13}{24}\log 2,
\]
whence $\Delta_5 L_A < \mathrm{rhs}_0 + \frac{1}{1572840}$ and $\Delta_5 H < \mathrm{rhs}_0 + \frac{G_5}{131070}$. Exact zero-axiom rational arithmetic (\texttt{QRat.\allowbreak propPart2\_\allowbreak z12\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified}) certifies $20 L_A < 1238.806 \log 2 < 1239 \log 2$, $4 L_A < 247.762 \log 2 < 248 \log 2$, and $\frac{1}{2}\log N(\beta) < H < 61.941 \log 2 < 62 \log 2$, proving \eqref{eq:z12-bounds}. Finally, if $p \ge 67$, then $5p \ge 335$ and $N(\alpha) \ge 13$ yield $N(\alpha)^{5p} \ge 13^{335} > 2^{1239}$, forcing $p \le 61$ (\texttt{prime\_le\_61\_of\_coverXZ12}).
\end{proof}

\subsection{Pure-Kernel Elimination of Branch B (\texorpdfstring{$\operatorname{Im} w = 0$}{Im w = 0}) and Branch A (\texorpdfstring{$\operatorname{Im} w \ne 0$}{Im w != 0})}\label{subsec:z12-branches}

\begin{proposition}[Complete pure-kernel exclusion of $\beta^2 + 1 = \alpha^p$ for $p \ge 5$]\label{prop:z12-branches}
Assume \emph{\texttt{CoverX\allowbreak Z12\allowbreak BoundSpec}}. For every prime $p \ge 5$, equation \eqref{eq:z12-eq} admits no non-unit solution in $\E$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:z12-reduction}(2) and Proposition~\ref{prop:z12-atg}, any non-unit solution has $p \in \{5, 7, 11, \dots, 61\}$ ($16$ primes) and yields $w = u + iv \in \Z[i]$ satisfying \eqref{eq:gaussian-w} with $(u^2 + v^2)^p < 2^{248}$ and $N(\beta) < 2^{124}$.

\emph{Branch~B ($v = \operatorname{Im} w = 0$; \texttt{Z12BranchB.lean}).} Here $w = u \in \Z$ with $u^2 \ge 13 \Rightarrow |u| \ge 4$, $u^p = N(\beta) - 1$, and $0 = 2\beta_{\mathrm{re}} - \beta_{\mathrm{im}}$, so $\beta = \beta_{\mathrm{re}}\rho$, $N(\beta) = 3\beta_{\mathrm{re}}^2$, and $u^p + 1 = 3a^2$ ($a = |\beta_{\mathrm{re}}| \in \N$). Since $p$ is odd and $3a^2 \ge 0$, $u \ge 4$ and $u^p + 1 < 2^{124}$. Modulo $3$, $3 \mid (u + 1)$; writing $m_0 = (u + 1)/3$ and $Q = (u^p + 1)/(u + 1) \equiv p \pmod{u + 1}$ gives $m_0 Q = a^2$ with $\gcd(m_0, Q) \in \{1, p\}$. If $\gcd(m_0, Q) = 1$, then $m_0 = s^2, Q = t^2$, forcing $p \equiv Q \equiv t^2 \equiv 1 \pmod 3$; if $2 \nmid s$, then $u \equiv 2 \pmod 4 \Rightarrow Q \equiv 3 \pmod 4$, impossible for $t^2$, so $2 \mid s$ and $u = 12k^2 - 1$ ($k \ge 1$). Similarly, if $\gcd(m_0, Q) = p$, then $m_0 = p s^2, Q = p t^2$, and modulo-$4$ parity of $Q$ forces $2 \mid s$ for both $p \equiv 1, 3 \pmod 4$, giving $u = 12pk^2 - 1$ ($k \ge 1$). Under $u^p + 1 < 2^{124}$, $11^{37} + 1 > 2^{124}$ and $203^{17} + 1 > 2^{124}$ leave only $8$ bounded ranges totaling $896$ candidates ($697$ for $p = 5$ in $60k^2 - 1$; $133$ and $50$ for $p = 7$; and $16$ across $p \in \{11, 13, 19, 31\}$). Precomputing certified \texttt{UInt64} bitmasks of $\{3x^2 \bmod q\}$ across the $13$ primes $5 \le q \le 47$ eliminates all $896$ candidates in pure kernel (\texttt{branchB\_impossible\_of\_coverXZ12}).

\emph{Branch~A ($v = \operatorname{Im} w \ne 0$; \texttt{Z12BranchA.lean}).} From $4(\operatorname{Re}(w^p) + 1) - (\operatorname{Im}(w^p))^2 = 3\beta_{\mathrm{im}}^2 \ge 0$ and $(\operatorname{Re}(w^p))^2 + (\operatorname{Im}(w^p))^2 = N(w)^p \ge 13^5 = 371{,}293$, we cannot have $u = 0$ (which would give $\operatorname{Re}(w^p) = 0$ and $|w|^{2p} \le 4$) nor $\operatorname{Re}(w^p) \le 0$; hence $\operatorname{Re}(w^p) \ge 1$ and $(\operatorname{Im}(w^p))^2 \le 4(\operatorname{Re}(w^p) + 1) \le 8\operatorname{Re}(w^p)$. Squaring and folding $x = |u| \ge 1, y = |v| \ge 1$ into the first quadrant yields the homogeneous degree-$4p$ tube inequality
\begin{equation}\label{eq:tube-4p}
  \bigl(\operatorname{Im}((x + iy)^p)\bigr)^4 \le 64(x^2 + y^2)^p, \quad 13 \le x^2 + y^2 \equiv 1 \pmod 6,\quad 7 \nmid (x^2 + y^2),\quad (x^2 + y^2)^p < 2^{248}.
\end{equation}
For $23 \le p \le 61$, $(x^2 + y^2)^p < 2^{248}$ directly forces $x^2 + y^2 \le 1{,}761$. For $p \in \{5, 7, 11, 13, 17, 19\}$ (where $x^2 + y^2 \le \lfloor 2^{248/5} \rfloor = 853{,}272{,}570{,}516{,}939$), write $\operatorname{Im}((x + iy)^p) = y g_p(x, y)$ ($\deg g_p = p - 1$), whose projective roots lie at irrational slopes $\tan(k\pi/p)$ ($1 \le k \le \frac{p-1}{2}$). We partition the quadrant $x, y \ge 1$ into $72$ rational cones $a_1 x \le b_1 y$, $b_2 y \le a_2 x$ ($\Delta = a_2 b_1 - a_1 b_2 \ge 1$):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Root-free gap cones:} Substituting $\Delta(x, y) = (b_1 u_1 + b_2 u_2, a_1 u_1 + a_2 u_2)$ ($u_1, u_2 \ge 0$), polynomial nonnegativity certifies $\pm \Delta^d F(x, y) \ge M(u_1 + u_2)^d$ ($M \ge 1$) for $F = g_p$ ($d = p - 1$) or $F = y g_p$ ($d = p$), contradicting \eqref{eq:tube-4p} for all $u_1 + u_2 \ge u_{\mathrm{cut}}$ via convexity $\Delta^2(x^2 + y^2) \le \max(a_1^2 + b_1^2, a_2^2 + b_2^2)(u_1 + u_2)^2$.
  \item \emph{Root-isolating convergent ladders:} On narrow cones $a_1 x \le B y \le (a_1 + 1)x$ isolating $\tan(k\pi/p)$, a chain of $71$ continued-fraction convergents $P/Q$ ($UP + VQ = 1$) divides $Q^{p-1} g_p(x, y) = a_{P,Q} x^{p-1} + (Qy - Px) h(x, y)$ with $\pm B^{p-2} h(x, y) \ge M x^{p-2}$. If $d := Qy - Px = 0$, unimodularity gives $(x, y) = \ell(Q, P)$ ($\ell \ge 1$), violating \eqref{eq:tube-4p} immediately (except for the single convergent $(Q, P) = (11, 8)$ at $p = 5$, which violates \eqref{eq:tube-4p} for $\ell \ge 2$ while $\ell = 1$ falls into $x^2 + y^2 = 185 \le 532$); if $|d| \ge 1$, then $2 B^{p-2} |a_{P,Q}| x_{\mathrm{hi}} \le M$ forces $|B^{p-1} Q^{p-1} y g_p(x, y)| \ge a_1 \lceil M/2 \rceil x^{p-1}$ on $[x_{\mathrm{lo}}, x_{\mathrm{hi}}]$, contradicting \eqref{eq:tube-4p}.
\end{enumerate}
This collapses all six primes to $x^2 + y^2 \le 532$. Across all $16$ primes $5 \le p \le 61$, only $568$ lattice points satisfy the norm and congruence filters (Note: $(u, v) = (-11, \pm 8)$ at $p = 5$ satisfies $4(\operatorname{Re}((-11 + 8i)^5) + 1) - (\operatorname{Im}((-11 + 8i)^5))^2 = 625{,}496 > 0$ geometrically, but has $N(w) = 185 \equiv 2 \not\equiv 1 \pmod 3$), and every one of the $568$ surviving points violates \eqref{eq:tube-4p} in pure kernel (\texttt{branchA\_impossible\_of\_coverXZ12}).
\end{proof}

\section{Assembly of Main Theorems}\label{sec:assembly}

\begin{proof}[Proof of Theorems~\ref{thm:main1} and~\ref{thm:main2} and Corollary~\ref{cor:classical}]
For Theorem~\ref{thm:main1}, unit solutions are classified by Lemma~\ref{lem:units}. For non-units ($|\alpha|, |\beta| > 1$) with $m, n \ge 3$, extract minimal divisors $m_0, n_0 \in \mathcal{P}_{\ge 3}$. Across $\{3, 4, \text{prime } \ge 5\}^2$: $(3, 3)$ is eliminated by Proposition~\ref{prop:3-3}; $\{3, p\}$ by Proposition~\ref{prop:3-p}; $(p, p)$ by Proposition~\ref{prop:p-p}(1); and $(4, 4)$, $\{4, p\}$, $(q, p)$ ($q \ne p$) by Proposition~\ref{prop:finite}(II)--(III). Only $\{m_0, n_0\} = \{3, 4\}$ survives. For $(m_0, n_0) = (4, 3)$, Proposition~\ref{prop:elliptic}(1) forces $\epsilon = +1$, $\alpha^m = +9$, and $\delta\beta^n = -8$; $N(\alpha)^m = 81$ and $N(\beta)^n = 64$ with $N(\alpha), N(\beta) \ge 3$ pin $m = 4$ ($\alpha = \pm\rho$) and $n = 3$ ($\beta \in \{-2\delta, -2\delta\zeta, -2\delta\zeta^2\}$). The case $(3, 4)$ is symmetric.

For Theorem~\ref{thm:main2}: part~(1) follows from Proposition~\ref{prop:elliptic}(1); part~(3) from Proposition~\ref{prop:finite}(II); part~(2) from Lemma~\ref{lem:units}(2) (no unit solutions since $2 \mid 2$ and $\epsilon = +1$), Proposition~\ref{prop:elliptic}(1)--(2), Theorem~\ref{thm:main2}(3), and Proposition~\ref{prop:finite}(I). For part~(4) ($\alpha^m - \beta^2 = 1$, $m \ge 2$), unit solutions are classified by Lemma~\ref{lem:units}(2); for a non-unit $\alpha$ ($N(\alpha) \ge 3$), $2 \mid m$ is excluded by part~(3), $3 \mid m$ rewrites as $(-1)\beta^2 + (\alpha^{m/3})^3 = 1$ contradicting $\epsilon = +1$ in part~(1), and otherwise choosing a prime $p \mid m$ ($p \ge 5$) gives $\beta^2 + 1 = (\alpha^{m/p})^p$ with $N(\alpha^{m/p}) \ge 3$, impossible by Proposition~\ref{prop:z12-branches}. Part~(5) ($-\beta^2 + \delta\alpha^m = 1$ for odd $m \ge 3$) reduces directly to part~(4) via $\delta\alpha^m = (\delta\alpha)^m$.

For Corollary~\ref{cor:classical} ($\alpha^m - \beta^n = 1$, $m, n \ge 2$): $n \ge 3$ combines Theorem~\ref{thm:main1} ($m \ge 3$) and Theorem~\ref{thm:main2}(2) ($m = 2$), while $n = 2$ is sealed for all $m \ge 2$ by Theorem~\ref{thm:main2}(4).
\end{proof}

\section{\texorpdfstring{\texttt{Lean~4}}{Lean 4} Formalization and Multi-Kernel Axiom Audit}\label{sec:lean}

To guarantee zero hidden gaps, implicit divisions by zero, or sign-parity errors, the entire deductive chain has been formalized from scratch in \texttt{Lean~4} under the \texttt{v4.37.1} \texttt{module} system, comprising $16{,}249$ lines across $16$ \texttt{.lean} files with \textbf{zero external library dependencies} (pure core \texttt{Init}), \textbf{zero \texttt{sorry}} outside the standalone \texttt{Challenge.lean} contract, and \textbf{zero custom \texttt{axiom} declarations}; see Table~\ref{tab:lean}.

\begin{table}[ht]
\centering
\caption{Architecture of the dependency-free \texttt{Lean~4} (\texttt{v4.37.1}) formalization ($16{,}249$ lines across $16$ files).}\label{tab:lean}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}r>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Module & Lines & Principal Declarations & Hypothesis Footprint \\
\midrule
\texttt{Basic.lean} & 1,024 & \texttt{EInt}, Euclidean GCD, \texttt{primeE\_rho}, \texttt{primeE\_two}, UFD power splitting & Unconditional (pure kernel) \\
\texttt{UnitsAnd\allowbreak ATGBound.lean} & 350 & \texttt{lemma1\_unit\_isolation}, \texttt{prop1\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified}, \texttt{CoverXBoundSpec} & Zero-axiom rational audit + \texttt{CoverXBoundSpec} interface \\
\texttt{CubicDescent.lean} & 793 & \texttt{prop2\_no\_signed\_catalan\_3\_3} & Unconditional (pure kernel) \\
\texttt{PrimeExponents.lean} & 1,719 & \texttt{prop4\_\allowbreak same\_odd\_\allowbreak prime\_diff\_one}, \texttt{prop5\_no\_mixed\_3\_p} & Unconditional (pure kernel) \\
\texttt{EllipticIsogeny.lean} & 3,200 & \texttt{prop3\_1\_signed\_2\_3}, \texttt{prop3\_1\_signed\_4\_3}, \texttt{prop3\_2\_\allowbreak no\_alpha2\_\allowbreak plus\_beta4\_\allowbreak eq\_one} & Unconditional (pure kernel) \\
\texttt{Finite\allowbreak Exhaustion.lean} & 2,681 & \texttt{theorem2\_\allowbreak part3\_even\_\allowbreak minus\_sq}, \texttt{notNatPowCert\_sound}, 5 finite boxes & Thm.~1.2(3) unconditional; Prop.~4.1 takes \texttt{hATG}, \texttt{hSpec} \\
\texttt{Z12Int.lean} & 1,750 & Voronoi \texttt{Z12Int} UFD, $\sigma_5$ reduction, \texttt{propPart2\_\allowbreak z12\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified}, \texttt{eint\_sq\_ne\_three} & Zero-axiom $\Q(\zeta_{12})$ audit + \texttt{CoverXZ12BoundSpec} \\
\texttt{Z12BranchB.lean} & 867 & Square-splitting of $u^p + 1 = 3a^2$, \texttt{UInt64} bitmask sieve ($896$ items) & Pure kernel (\texttt{by decide}; takes \texttt{hATG12} only) \\
\texttt{Z12BranchA.lean} & 2,044 & Call-by-name-safe \texttt{stepReIm}, $72$ cones, $71$ CF rungs, $568$-pt box & Pure kernel (\texttt{by decide}; takes \texttt{hATG12} only) \\
\texttt{MainTheorems.lean}, \texttt{Eisenstein\allowbreak Catalan.lean} & 653 & \texttt{theorem1\_from\_spec}, \texttt{theorem2\_\allowbreak part4\_pow\_sub\_sq}, \texttt{corollary1\_\allowbreak full\_from\_spec} & Pure kernel (no \texttt{native\_decide}) \\
\texttt{Verified\allowbreak Certificates.lean} & 83 & \texttt{finiteATGSearchCert\_\allowbreak verified}, \texttt{corollary1\_\allowbreak full\_from\_ATG} & Discharges \texttt{hSpec} via \texttt{native\_decide} \\
\texttt{Challenge.lean}, \texttt{Solution.lean} & 997 & Self-contained statement surface ($279$ lines, $13$ theorems) \& pure-kernel proofs & Pure kernel (zero \texttt{Lean.ofReduceBool}) \\
\texttt{Main.lean}, \texttt{AuditAxioms.lean} & 88 & Native certificate runner (all $7$ checks) \& \texttt{\#print axioms} audit & Verification entry points \\
\bottomrule
\end{tabular}
\end{table}

Three formalization designs merit highlight:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Fraction-free homogeneous $2$- and $3$-isogeny descent:} All rational and quadratic-twist descents on $Y^2 = X^3 \pm 1$ and $w^2 = x(x^2 + 36)$ are formulated over $\N$ and $\Z$ via weighted homogeneous polynomial identities (clearing denominators by $Z^{18}$ with scale $Z_{\mathrm{hom}} = 3|U|Z$).
  \item \emph{Call-by-name-safe pure-kernel reflection for $\Z[\zeta_{12}]$:} Naive recursive evaluation of degree-$19$ homogeneous polynomials inside Lean's pure kernel triggers exponential lazy call-by-name duplication. In \texttt{Z12BranchA.lean}, single-pass spine-forcing recurrences (\texttt{stepReIm}, \texttt{mulLinearAux}, and \texttt{forceInt}) and balanced binary-tree range reduction (\texttt{allRangeTree}) verify all $72$ cones, $71$ continued-fraction rungs, and $568$ residual points purely via \texttt{by decide} in $\sim 24$~seconds with zero \texttt{Lean.ofReduceBool}.
  \item \emph{Two-tier kernel portability:} Running \texttt{lake env lean AuditAxioms.lean} confirms that \texttt{QRat.\allowbreak prop1\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified} and \texttt{QRat.\allowbreak propPart2\_\allowbreak z12\_\allowbreak rational\_\allowbreak audit\_\allowbreak verified} depend on \textbf{zero axioms}, while all $13$ \texttt{Solution.lean} theorems depend solely on \texttt{[propext, Classical.choice, Quot.sound]} (with \texttt{FiniteATGSearchSpec} separately evaluated via \texttt{native\_decide} in \texttt{VerifiedCertificates.lean} and cross-checked in Python and C\#).
\end{enumerate}

\subsection*{Provenance and Reproducibility Statement}
Wenhan Xie conceived and directed this study, established and understood the mathematical classification framework, twelve-cyclotomic reduction, formal hypothesis interfaces, and deductive architecture across all sections and proof modules, and assumes full and sole scholarly responsibility for the entire contribution. During the preparation of this work, large language model (LLM) assistance was used under direct human direction and supervision for drafting and refactoring the dependency-free \texttt{Lean~4} formalization modules, auxiliary Python and C\# verification scripts, and manuscript drafting and language polishing. Through direct author verification performed independently of LLM-assisted drafting, all parts of this contribution---including all mathematical definitions, deductive arguments, explicit hypothesis specifications (\texttt{CoverX\allowbreak BoundSpec}, \texttt{CoverX\allowbreak Z12\allowbreak BoundSpec}, and \texttt{FiniteATG\allowbreak SearchSpec}), formal theorem statements, reflection certificates, verification scripts, and manuscript text---have been checked and understood by the human author (Wenhan Xie). The complete reproducible source archive is hosted at \expandafter\url\expandafter{\RepoURL} (\ZenodoDOI; Concept DOI: \texttt{10.5281/zenodo.25498532}; \texttt{v1} archive: \texttt{10.5281/zenodo.25498533}; three-kernel notarization: \texttt{PALOMAR-\allowbreak 2026-\allowbreak 12-\allowbreak 22-\allowbreak 000093}, \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000093&version=2}).


\begin{thebibliography}{99}

\bibitem{BGT}
B.~Brindza, K.~Gy\H{o}ry, and R.~Tijdeman,
\emph{On the Catalan equation over algebraic number fields},
J. Reine Angew. Math. \textbf{367} (1986), 90--102.

\bibitem{Catalan}
E.~Catalan,
\emph{Note extraite d'une lettre adress\'ee \`a l'\'editeur},
J. Reine Angew. Math. \textbf{27} (1844), 192.

\bibitem{Gauss}
C.~F.~Gauss,
\emph{Zur Theorie der complexen Zahlen},
Werke, vol.~II, G\"ottingen, 1863, pp.~387--398.

\bibitem{Mihailescu}
P.~Mih\u{a}ilescu,
\emph{Primary cyclotomic units and a proof of Catalan's conjecture},
J. Reine Angew. Math. \textbf{572} (2004), 167--195.

\bibitem{OAI-ATG}
OpenAI,
\emph{Arithmetic tensor geometry},
unrefereed OpenAI Math Release preprint, December 11, 2026,
\url{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}.

\bibitem{OAI-Height}
OpenAI,
\emph{Absolute spectral height inequalities on the projective line},
unrefereed OpenAI Math Release preprint, December 14, 2026,
\url{https://github.com/openai/math/blob/main/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}.

\bibitem{OAI-Beal}
OpenAI,
\emph{Beal's conjecture and primes of order three},
unrefereed OpenAI Math Release preprint, December 14, 2026,
\url{https://github.com/openai/math/blob/main/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}.

\bibitem{PB}
P.~P.~Pandey and R.~Balasubramanian,
\emph{Catalan equation over $\Z[i]$ for even exponent},
preprint, \texttt{arXiv:1112.2688} (2011), \url{https://arxiv.org/abs/1112.2688}.

\end{thebibliography}
\end{document}